\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[letterpaper,hmargin=1.04in,vmargin=1.07in,includefoot,footskip=19pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,60,96}
\usepackage[colorlinks=true,allcolors=ink,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A one-sided discrepancy bound for rational intervals and large (k,l)-sum-free subsets},
  pdfauthor={Kai Huang},pdfsubject={Additive combinatorics and discrepancy theory},
  pdfkeywords={sum-free subsets, discrepancy, dilates, rational intervals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf{1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Frac}{\operatorname{Frac}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Rational intervals and sum-free subsets]{A one-sided discrepancy bound for rational intervals\\
and large $(k,\ell)$-sum-free subsets}
\author{Kai Huang}
\makeatletter
\renewcommand{\@settitle}{%
  \global\topskip20pt\relax
  \begin{center}\large\bfseries\@title\end{center}}
\renewcommand{\@setauthors}{%
  \begin{center}\normalsize\scshape\authors\par
  \vspace{3pt}\normalfont\small Nankai University, Tianjin, China\end{center}}
\makeatother
\date{December 26, 2026}
\AtBeginDocument{%
  \addtolength{\abovedisplayskip}{-1pt}%
  \addtolength{\belowdisplayskip}{-1pt}}
\AddToHook{env/thebibliography/begin}{\raggedright}
\begin{document}
\begin{abstract}
Fix $I=[\alpha,\beta)$ with rational endpoints $0<\alpha<\beta<1$.
We prove that there is a constant $c_I>0$, depending only on $I$, such
that for every set of $N\ge1$ positive integers, some dilation modulo
one places at least $N|I|+c_I\sqrt{\log N}$ of its elements in $I$.
It follows that for each fixed pair of integers $k>\ell\ge1$, every
such set contains a $(k,\ell)$-sum-free subset of size at least
$N/(k+\ell)+c_{k,\ell}\sqrt{\log N}$ for some $c_{k,\ell}>0$ depending
only on $k$ and $\ell$. This answers a question of Jing and Wu.
We extend the middle-third argument of Han and Zhong by choosing a
prime that sends both endpoints to their negatives modulo one. Adding a
reflected dilate of the centered indicator then restores exact
cancellation on the corresponding prime grid while preserving a
one-sided bound.
\end{abstract}
\maketitle

\section{Introduction}

Let $A$ be a set of $N$ positive integers, and let $\fr{u}$ denote the
fractional part of $u$. For an interval $I\subset(0,1)$, the count
$\#\{a\in A:\fr{ax}\in I\}$ has mean $N|I|$ as $x$ ranges over $[0,1)$.
How far above the mean can one go if only $N$ and $I$ are known?
For the middle third, Han and Zhong~\cite[Theorem~1.1]{HZ} proved a
gain of at least $c\sqrt{\log N}$.

\begin{theorem}\label{thm:interval}
Let $0<\alpha<\beta<1$ be rational and let $I=[\alpha,\beta)$.
There is a constant $c_I>0$ such that every set $A$ of $N\ge1$
positive integers satisfies
\begin{equation}\label{eq:main}
 \max_{0\le x<1}\#\{a\in A:\fr{ax}\in I\}
 \ \ge\ N(\beta-\alpha)+c_I\sqrt{\log N}.
\end{equation}
The same bound holds for the open interval $(\alpha,\beta)$.
\end{theorem}

The count takes finitely many values, so the maximum exists.
Both intervals give the same maximum. Since $A$ is finite and its
elements are positive, a sufficiently small increase in $x$ moves
every point counted in $[\alpha,\beta)$ into its interior.

For a subset $B$ of an abelian group and an integer $h\ge1$, write
$hB=\{b_1+\cdots+b_h:b_i\in B\}$, allowing repetitions.
We call $B$ \emph{$(k,\ell)$-sum-free} if $kB\cap\ell B=\varnothing$.
For integers $k>\ell\ge1$, put
\[
 M_{k,\ell}(N)=\min_{\substack{A\subset\N\\ |A|=N}}
       \max\{|B|: B\subseteq A,\ kB\cap\ell B=\varnothing\},
 \qquad \N=\{1,2,\ldots\}.
\]

\begin{corollary}\label{cor:main}
For every $k>\ell\ge1$ there exists $c_{k,\ell}>0$ such that
\[
 M_{k,\ell}(N)\ge \frac{N}{k+\ell}+c_{k,\ell}\sqrt{\log N}
 \qquad (N\ge1).
\]
In fact, every $N$-element set $A\subset\N$ has such a subset of the form
\[
 B=\{a\in A:\ell/D\le\fr{ax}<k/D\},\qquad D=k^2-\ell^2,
\]
for a suitable $x\in[0,1)$.
\end{corollary}

\begin{proof}
Take $I=[\ell/D,k/D)$, the half-open version of the interval used by
Kravitz~\cite[proof of Lemma~6]{Kravitz} and by Jing and Wu~\cite[Lemma~4.2]{JW}.
For $u_1,\dots,u_k,v_1,\dots,v_\ell\in I$, one has
\[
 0=\frac{k\ell-\ell k}{D}
 <\sum_{i=1}^k u_i-\sum_{j=1}^{\ell} v_j
 <\frac{k^2-\ell^2}{D}=1.
\]
Thus the two sums are distinct modulo one. For $B=\{a\in A:\fr{ax}\in I\}$,
an equality between sums of these lengths in $B$ would yield an equality
modulo one upon multiplication by $x$, which is impossible. Applying
Theorem~\ref{thm:interval} with $|I|=1/(k+\ell)$ completes the proof.
\end{proof}

\subsection*{Relation to previous work}
Bajnok~\cite[Problem~G.41]{Bajnok} posed the corresponding extremal problem
for finite abelian groups. For positive integers, Jing and
Wu~\cite[Theorem~1.1(i),(iv)]{JW} determined the leading term
\[
 M_{k,\ell}(N)=N/(k+\ell)+o(N).
\]
This extends results of Eberhard, Green and Manners~\cite{EGM}
for $(2,1)$ and of Eberhard~\cite{Eberhard} for $(k,1)$.
Jing and Wu asked whether $M_{k,\ell}(N)-N/(k+\ell)$ tends to infinity
for every pair $k>\ell\ge1$. Corollary~\ref{cor:main} proves Conjecture~3
of~\cite[\S9]{JW} for $k\ge\ell+2$ and covers $k=\ell+1$ as well.
Together with their asymptotic formula, this yields both inequalities
in~\cite[Conjecture~2]{JW} for all sufficiently large $N$.
For the strict lower bound, one may take
$\omega(N)=\tfrac12 c_{k,\ell}\sqrt{\log N}$.

The open interval $(\ell/D,k/D)$ has maximum possible measure among
measurable $(k,\ell)$-sum-free subsets of the circle~\cite[Theorem~3]{Kravitz}
(see also~\cite[Proposition~4.1]{JW} for open sets), and it does not
depend on $A$. Thus \eqref{eq:main} answers the analytic question
in~\cite[Conjecture~3]{JWnote} when the equality displayed there is read
as a lower bound, as in~\cite[Theorem~1.1]{JWnote}. Here we use the
arXiv numbering for~\cite{JW,JWnote} and reverse the parameter order
of~\cite{JWnote}.

Stronger bounds are known for certain pairs. Bourgain~\cite{Bourgain}
treated $(3,1)$. Jing and Wu obtained gains of order at least
$\log N/\log\log N$ for $k=3\ell$ and $k=5\ell$~\cite[Theorem~1.1(ii),(iii)]{JW}
and for $(k,\ell)=(4m,2m)$ with $m\ge1$~\cite[Theorem~1.1]{JWnote}.

For $(2,1)$, Erd\H{o}s~\cite{Erdos} proved the bound $N/3$ by averaging.
Alon and Kleitman~\cite{AK} and Bourgain~\cite{Bourgain} obtained
additive constant improvements. Bedert~\cite{Bedert} proved a gain of
order at least $\log\log N$. Han and Zhong~\cite{HZ} and then
Hokanson~\cite{Hok} improved this lower bound.
Zhang~\cite{Zhang} proved that $M_{2,1}(N)\le N/3+O(N/\log N)$.

\subsection*{The choice of prime}
The argument of Han and Zhong combines averaging over three translates,
as in Shakan~\cite[Lemma~2]{Shakan}, with a convexity estimate.
The centered indicator of the middle third sums to zero on every
translate of the three-point grid. For a general interval of length $w$,
such cancellation on a $p$-point grid requires $pw\in\Z$, since the
number of grid points in the interval is an integer. For example, no
prime works for $w=1/6$. We choose a prime $p$ congruent to
$-1$ modulo a common denominator of the endpoints. The grid sum then
equals the negative of a reflected centered indicator at scale $p$.
This supplies a correction that restores exact cancellation while
preserving the one-sided bound. We use the first
jump of the reflected term to detect each occupied $p$-adic level.

\section{Reflection and exact cancellation}\label{sec:reflection}

Write $\T=\R/\Z$, and let $\mu$ denote normalized Lebesgue measure on
$\T$. We identify each point with its representative in $[0,1)$. Fix
$I=[\alpha,\beta)$ as in Theorem~\ref{thm:interval}, set
$w=\beta-\alpha$, and choose a common denominator $D\ge1$ of $\alpha$
and $\beta$. For Corollary~\ref{cor:main}, we may take $D=k^2-\ell^2$.
By Dirichlet's theorem~\cite{Davenport}, there exists a prime
$p\equiv-1\pmod D$. Fix such a prime and set
\[
 I^-=[1-\beta,1-\alpha),\qquad
 f=\one_I-w,\qquad f^-=\one_{I^-}-w.
\]
Both functions are right-continuous. Define
\begin{equation}\label{eq:g}
 g(u)=p f(u)+f^-(pu).
\end{equation}
For a finite set $B\subset\N$, write
\[
 F_B(x)=\sum_{b\in B}f(bx),\qquad
 G_B(x)=\sum_{b\in B}g(bx),\qquad
 T_B=\max_{x\in\T}F_B(x).
\]

\begin{lemma}\label{lem:reflection}
For every $u\in\T$ one has
\begin{equation}\label{eq:grid}
 \sum_{r=0}^{p-1} f(u+r/p)=-f^-(pu),\qquad
 \sum_{r=0}^{p-1} g(u+r/p)=0.
\end{equation}
Moreover, $g(0)=-(p+1)w$ and $G_B(x)\le(p+1)T_B$ for all $x\in\T$.
\end{lemma}

\begin{proof}
The fractional-part identity
\[
 \sum_{r=0}^{p-1}\fr{v+r/p}=\fr{pv}+\frac{p-1}{2}
\]
follows by writing $pv=\lfloor pv\rfloor+\fr{pv}$ and permuting residues
modulo $p$. Applying it to the difference
$f(u)=\fr{u-\beta}-\fr{u-\alpha}$ gives
\[
 \sum_{r=0}^{p-1} f(u+r/p)
 =\fr{pu-p\beta}-\fr{pu-p\alpha}
 =\fr{pu+\beta}-\fr{pu+\alpha}
 =-f^-(pu).
\]
The second equality holds because $(p+1)\alpha$ and $(p+1)\beta$ are integers.
The reflected term in \eqref{eq:g} is constant on this grid, which yields
the second identity in \eqref{eq:grid}. The value of $g(0)$ follows since
neither interval contains $0$.

For fixed $v\in\T$, the equality $f^-(v)=f(-v-t)$ holds for all
sufficiently small $t>0$. Indeed, as $t$ decreases to zero, the
condition $\fr{-v-t}\in I$ stabilizes to $\fr{-v}\in(\alpha,\beta]$,
which characterizes membership of $v$ in the reflected interval.
For fixed $x$, choose $\varepsilon>0$ small enough that this equality
holds with $v=pbx$ and $t=b\varepsilon$ for every $b\in B$. Then
\[
 G_B(x)=pF_B(x)+F_B(-px-\varepsilon)\le(p+1)T_B.
 \qedhere
\]
\end{proof}

\section{A uniform measure estimate}\label{sec:mass}

We adapt the argument of Han and Zhong~\cite[\S4, proof of Lemma~2.1]{HZ}.
For the middle third, a jump of $F_B$ at one reduced fraction forces
jumps at all reduced fractions of the same denominator. For $G_B$, it
suffices to find jumps at a fixed positive proportion of them.

\begin{lemma}\label{lem:mass}
There exists $\rho=\rho(D)>0$ such that, for every nonempty finite
$B\subset\N$,
\[
  \mu\{x\in\T:|G_B(x)|\ge 1/2\}\ge\rho .
\]
\end{lemma}

\begin{proof}
Write $\Delta H(x)=H(x+)-H(x-)$ for the jump of a step function.
For a half-open interval $[a,b)\subset(0,1)$, set
$e_{a,b}(v)=\one_{\{a\}}(v)-\one_{\{b\}}(v)$ on $\T$.
Since the frequencies are positive,
\begin{equation}\label{eq:jump}
 \Delta G_B(x)=\sum_{b\in B}
  \bigl(p\,e_{\alpha,\beta}(bx)+e_{1-\beta,1-\alpha}(pbx)\bigr).
\end{equation}
Every jump is an integer, and the set $S=\{x:\Delta G_B(x)\ne0\}$ is
finite, consists of rational points and omits $0$.

\smallskip\noindent\emph{A first jump.}
Let $b_*=\max B$ and $x_*=(1-\beta)/(pb_*)$. Since
$(p+1)\alpha$ is a positive integer,
\[
 1-\beta<1-\alpha\le p\alpha .
\]
Thus $0< bx_*<\alpha$ for all $b\in B$, while
$pbx_*\le1-\beta$ with equality precisely when $b=b_*$.
It follows from \eqref{eq:jump} that $\Delta G_B(x_*)=1$.

\smallskip\noindent\emph{Jumps at a given denominator.}
Let $d\ge2$, let $(u,d)=1$ and put $q=\gcd(d,D)$.
For any integer $n\ge1$ and any endpoint $r/D$ appearing in
\eqref{eq:jump},
\[
 n\frac{u}{d}\equiv\frac{r}{D}\pmod 1
 \quad\Longleftrightarrow\quad
 d\mid Dn\quad\text{and}\quad u\,\frac{Dn}{d}\equiv r\pmod D .
\]
When $d\mid Dn$, the coprimality of $d/q$ and $D/q$ gives $d/q\mid n$,
so $q(Dn/d)$ is divisible by $D$. Hence the congruence above, and
therefore $\Delta G_B(u/d)$, depends only on $u\bmod q$ among reduced
numerators. The reduction homomorphism
\[
 (\Z/d\Z)^\times\longrightarrow(\Z/q\Z)^\times
\]
is surjective. Indeed, by the Chinese remainder theorem, any unit modulo
$q$ lifts to an integer congruent to $1$ modulo each prime dividing $d$
but not $q$. The fibers of the reduction map thus have size $\varphi(d)/\varphi(q)$,
where $\varphi$ is Euler's totient function. Since $q\mid D$, the same
surjectivity gives $\varphi(q)\le\varphi(D)$.

Let $\mathcal D$ be the set of reduced denominators of points in $S$.
Write $\Frac(\mathcal D)$ for the set of all reduced fractions in $\T$
with denominator in $\mathcal D$, and put $J=\#\Frac(\mathcal D)$.
Since $S$ is nonempty, so is $\mathcal D$. Each $d\in\mathcal D$
contributes at least $\varphi(d)/\varphi(D)$ points to $S$, and hence
\begin{equation}\label{eq:density}
 \#S\ge\frac{J}{\varphi(D)},\qquad
 J=\sum_{d\in\mathcal D}\varphi(d)>0.
\end{equation}

\smallskip\noindent\emph{Isolating jumps.}
Han and Zhong~\cite[Lemma~3.3]{HZ} deduce the following estimate
from Koukoulopoulos, Maynard and Yang~\cite[Lemma~6.1 and Proposition~7.2]{KMY}.
For every nonempty finite
$\mathcal D\subset\{2,3,\ldots\}$ and $0<\delta<1/4$,
\begin{equation}\label{eq:spacing}
 \#\bigl\{(x,y)\in\Frac(\mathcal D)^2:
         0<\dist_{\T}(x,y)\le\delta/J\bigr\}
 \le C_0\sqrt{\delta}\,J ,
\end{equation}
where $C_0>0$ is an absolute constant and $\dist_\T$ denotes circular
distance. Choose
\[
 \delta=\min\left\{\frac15,\frac{1}{4C_0^2\varphi(D)^2}\right\},
 \qquad R=\frac{\delta}{J}.
\]
Because \eqref{eq:spacing} counts ordered pairs, at most $J/(2\varphi(D))$
points of $S$ lie within distance $R$ of another point of $S$.
By \eqref{eq:density}, at least $J/(2\varphi(D))$ points of $S$ remain.

At each remaining point, the two one-sided limits of $G_B$ differ
by a nonzero integer, so one of them has absolute value at least $1/2$.
Since no other point of $S$ lies within distance $R$, that value
persists on the adjacent open arc of length $R/2$ on the corresponding
side, and the resulting arcs are pairwise disjoint. Together they have
measure at least
\[
 \frac{J}{2\varphi(D)}\frac R2=\frac{\delta}{4\varphi(D)}.
\]
This proves the lemma with $\rho=\delta/(4\varphi(D))$.
\end{proof}

\section{Counting the occupied levels}

\begin{proof}[Proof of Theorem~\ref{thm:interval}]
Let $|A|=N\ge1$, $T=T_A$ and $U=(p+1)T$. For $j\ge0$, set
\[
 A_j=\{a\in A:p^j\mid a\},\qquad
 B_j=A_j\setminus A_{j+1},\qquad M_j(x)=U-G_{A_j}(x).
\]
Choose an integer $h>0$ with $p^h>\max A$, so that $M_h\equiv U$.
Let $L$ be the number of indices $j$ for which $B_j$ is nonempty.
We compare two bounds on $L$ using the argument of~\cite[\S2]{HZ}.

\smallskip\noindent\emph{The estimate at zero.}
For $a=p^jb\in B_j$, the values $br\bmod p$ cover all residue classes
as $r$ ranges from $0$ to $p-1$. Thus \eqref{eq:grid} gives
\[
 \sum_{r=0}^{p-1}g\bigl(a(x+r/p^{j+1})\bigr)
 =\sum_{r=0}^{p-1}g(ax+br/p)=0 .
\]
For $a\in A_{j+1}$, the summand is independent of $r$, and we obtain
\begin{equation}\label{eq:rec}
 \frac1p\sum_{r=0}^{p-1}M_j(x+r/p^{j+1})=M_{j+1}(x).
\end{equation}
Lemma~\ref{lem:reflection} gives $M_0\ge0$. Induction using
\eqref{eq:rec} preserves nonnegativity and therefore yields
\begin{equation}\label{eq:dom}
 0\le M_j(x+r/p^{j+1})\le pM_{j+1}(x)\qquad(0\le r<p).
\end{equation}
When $B_j$ is empty, we have $M_j=M_{j+1}$. Applying \eqref{eq:dom}
with $x=r=0$ at the remaining levels and using $g(0)=-(p+1)w$ from
Lemma~\ref{lem:reflection} gives
\[
 U+(p+1)Nw=M_0(0)\le p^L M_h(0)=p^L U .
\]
Dividing by $p+1$ and using $Nw>0$ and $p^L\ge1$, we obtain
\begin{equation}\label{eq:lower}
 T+Nw\le p^L T,\qquad T>0 .
\end{equation}

\smallskip\noindent\emph{The cost of an occupied level.}
Let $\rho$ be as in Lemma~\ref{lem:mass}. Set
\[
 K=\frac{2pU}{\rho},\qquad
 \Phi(t)=\max\{K-t,0\}^2,\qquad
 E_j=\int_\T \Phi(M_j(x))\,d\mu(x).
\]
Since $M_j\ge0$, we have $0\le E_j\le K^2$. Fix $j$ with $B_j\ne\varnothing$.
Every positive integer dilation preserves $\mu$, and $g$ has mean zero.
Thus $\int_\T M_{j+1}\,d\mu=U$. By Markov's inequality,
\[
 \mu\{M_{j+1}>K/p\}\le pU/K=\rho/2.
\]
Since $M_{j+1}-M_j=G_{B_j}$, this bound and Lemma~\ref{lem:mass} show that the set
\[
 H_j=\{x:M_{j+1}(x)\le K/p,\quad
          |M_j(x)-M_{j+1}(x)|\ge1/2\}
\]
has measure at least $\rho/2$.

Set $z_r=M_j(x+r/p^{j+1})$ and $y=M_{j+1}(x)$.
By \eqref{eq:rec}, $y$ is their mean. Convexity gives
\[
 Q_j(x)=\frac1p\sum_{r=0}^{p-1}\Phi(z_r)-\Phi(y)\ge0 .
\]
If $x\in H_j$, then $y$ and all the $z_r$ lie in $[0,K]$ by
\eqref{eq:dom}. On this interval, $\Phi$ is quadratic, so
\[
 Q_j(x)=\frac1p\sum_{r=0}^{p-1}(z_r-y)^2
        \ge\frac{(z_0-y)^2}{p}\ge\frac{1}{4p}.
\]
Translation invariance now gives
$E_j-E_{j+1}=\int_\T Q_j\,d\mu\ge\rho/(8p)$.
Empty levels contribute zero, so summing over $0\le j<h$ yields
\[
 \frac{L\rho}{8p}\le E_0-E_h\le K^2,\qquad
 L\le\frac{32p^3(p+1)^2}{\rho^3}T^2 .
\]

\smallskip\noindent\emph{Conclusion.}
By \eqref{eq:lower} and the inequality $\log t\le t^2$ for $t>0$, we have
\[
 \log N\le L\log p+\log(T/w)
 \le\left(\frac{32p^3(p+1)^2\log p}{\rho^3}+w^{-2}\right)T^2 .
\]
Since $w^{-2}\le D^2$ and $p$ can be chosen in terms of $D$ alone, this proves~\eqref{eq:main}.
\end{proof}

\subsection*{Formal verification and use of AI}
The Lean~4 code in the repository below proves Theorem~\ref{thm:interval}
for both endpoint conventions. For Corollary~\ref{cor:main} it proves
the size bound and the disjointness of the two sumsets for a single
maximizing dilation. The repository also contains a
\href{https://github.com/Kk111777/kl-sumfree-lean/blob/30833aec07dd16b9b86028eeb3cd65895239f2b3/Spacing.md}{written proof}
of the spacing estimate~\eqref{eq:spacing} following Han and
Zhong~\cite[\S3]{HZ}. The Lean proof builds on HongJin He's
formalization of the Duffin--Schaeffer conjecture~\cite{He}.

\smallskip\noindent\textit{Repository.}\enspace
\url{https://github.com/Kk111777/kl-sumfree-lean}\enspace
(\href{https://github.com/Kk111777/kl-sumfree-lean/tree/30833aec07dd16b9b86028eeb3cd65895239f2b3}{commit~\texttt{30833aec07dd}}).

\smallskip
GPT-6.3 and Gemini Neon both assisted the author in developing the
ideas behind the proof and in writing the manuscript.

\end{document}